\documentclass[11pt]{amsart}
\usepackage[hyphens]{url}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}

\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathcal A}
\newcommand{\D}{\mathcal D}
\DeclareMathOperator{\sign}{sign}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\lk}{lk}
\DeclareMathOperator{\Area}{Area}

\newcommand{\orcidid}{0009-0000-5554-3174}

\title[Topological degree of fewnomial maps]{The maximal topological degree of fewnomial maps\\ in three and four variables}
\author{Laughing Bear}
\address{Independent researcher. ORCID: \href{https://orcid.org/\orcidid}{\orcidid}}
\date{December 3, 2026; version 2, December 2026 (credit to Hattori and Masuda, a reference to a preprint of S.~Levinstein and a note on later results added; no result changed)}

\begin{document}

\begin{abstract}
F.~Bihan asked for the largest topological degree of a map $F\colon\R^n_{>0}\to\R^n$ given by $n$ real polynomials with $N=n+k+1$ monomials in total, under genericity conditions on exponents and coefficients, and called the case $n=k=3$ the first open one.
We answer the question for $n=3$ and every $N$: the maximum of $|\deg F|$ is $\lfloor(3N-8)/4\rfloor$, and every smaller value occurs.
By Bihan's duality this also settles $k=3$ for every $n$.
For $n=4$ we prove
\[
\tfrac18(N-1)(N-3)\ \le\ \max|\deg F|\ <\ \tfrac1{16}(3N^2-11N)\qquad(N\text{ odd}),
\]
so the maximum grows quadratically in $N$ with leading constant between $1/8$ and $3/16$.
The upper bound comes from an identity, valid in every dimension and known in a stronger form from the theory of multi-fans of Hattori and Masuda, between the degree of a piecewise linear map of a triangulated sphere, the degrees of its vertex links, and the measures of certain orthants.
The lower bound is an explicit family on cyclic polytopes.
On cyclic polytopes the degree equals half the linking number of a polygon on $S^3$ with its antipodal image.
With computer assistance we determine the maximum for $N=9$ and $N=10$ (it is $6$ and $8$), observe that for $N=10$ the maximum over all simplicial $3$-spheres is $9$ and is attained only on a non-polytopal sphere, and give explicit systems of degree $11$ for $N=12$ and $16$ for $N=14$, above the cyclic family.
\end{abstract}

\maketitle

\section{Introduction}

Let $\A=\{a_1,\dots,a_N\}\subset\R^n$ and let $C$ be a real $n\times N$ matrix with columns $C_1,\dots,C_N$.
The map
\[
F(x)=\sum_{j=1}^N C_j\,x^{a_j},\qquad x\in\R^n_{>0},
\]
is a system of $n$ real \emph{fewnomials} with $N=n+k+1$ monomials in total.
Bihan \cite{D,B} showed that under the conditions $(U_A)$ and $(U_C)$ of Section~\ref{sec:setting} the Brouwer degree of $F$ on the positive orthant is well defined and is computed by a facet formula on the Newton polytope $\conv\A$.
He showed $|\deg F|<\tfrac12\min(M(n,N),M(k,N))$, where $M(d,N)$ is the maximal number of facets of a $d$-polytope with $N$ vertices, and that this is sharp when $n=2$ or $k=2$.
(Cyclic polytopes were used earlier to build systems with many positive solutions \cite{BSS}.) For $n,k\ge3$ he wrote that it is not known whether his bound is sharp, and called $n=k=3$ the first open case \cite[Introduction and \S5]{B}.
Let $\D(n,k)$ be the set of values of $|\deg F|$ over all such systems.

\subsection*{Results}
\begin{itemize}
\item \emph{Three variables} (Section~\ref{sec:n3}). $\D(3,k)=\{0,1,\dots,\lfloor(3k+4)/4\rfloor\}$ for every $k\ge1$; equivalently $\max|\deg F|=\lfloor(3N-8)/4\rfloor$. By Bihan's duality $\D(n,3)=\D(3,n)$ \cite[Thm.~3]{B}. In particular $\D(3,3)=\{0,1,2,3\}$, whereas \cite[Thm.~2]{B} gives $|\deg F|\le4$.
The upper bound is a Gauss--Bonnet argument; the lower bound glues a $7$-vertex gadget on which the degree is additive.
\item \emph{Four variables, general bounds} (Sections~\ref{sec:upper}--\ref{sec:lower}). An identity $n\deg=\sum_v w_v-X+Y$ for vertex maps in every dimension (due to Hattori and Masuda \cite{HM}, see Remark~\ref{rem:refine}(d)) gives $4|\deg|<2f_3-f_1/2$ for vertex maps on simplicial $3$-spheres, hence $\max|\deg F|<(3N^2-11N)/16$. An explicit family on cyclic polytopes with coefficients on the symmetric moment curve gives $(N-1)(N-3)/8$ for odd $N$.
\item \emph{Cyclic polytopes and linking} (Section~\ref{sec:linking}). For any vertex map on the boundary of the cyclic polytope $C(V,4)$, $\deg=\tfrac12\lk(\Gamma,-\Gamma)$, where $\Gamma$ is the closed geodesic $V$-gon through the normalised columns. The topological core is J.~Viro's theorem on the self-linking of knots in $\R P^3$ \cite{Viro}.
\item \emph{Exact values and records for $n=4$} (Sections~\ref{sec:exact}--\ref{sec:records}, computer-assisted). $\D(4,4)=\{0,\dots,6\}$ and $\D(4,5)=\D(5,4)=\{0,\dots,8\}$. Explicit systems of degree $11$ with $N=12$ and degree $16$ with $N=14$. Vertex maps of larger degree exist on simplicial $3$-spheres with $10$, $12$, $13$, $14$, $16$, $18$, $20$ vertices, but none of these spheres is polytopal.
\end{itemize}

\begin{table}[h]\centering
\begin{tabular}{rcccccccccc}\toprule
$N$ & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14\\\midrule
lower bound & 1 & 1 & 3 & 4 & 6 & 8 & 10 & 11 & 15 & 16\\
upper bound & 1 & 1 & 3 & 4 & 6 & 8 & 15 & 18 & 22 & 27\\
Bihan \cite[Thm.~2]{B} & -- & -- & -- & -- & 13 & 17 & 21 & 26 & 32 & 38\\\bottomrule
\end{tabular}
\caption{$\max\D(4,N-5)$, the largest $|\deg F|$ for four variables and $N$ monomials. For $N\le8$ the exact values are Bihan's ($N\le7$, \cite[Thm.~2$'$]{B}) or follow from Section~\ref{sec:n3} by duality ($N=8$); $N=9,10$ are Theorem~\ref{thm:exact}. Lower bounds for $N\ge11$: Theorem~\ref{thm:C} ($N=11,13$) and Propositions~\ref{prop:N12}, \ref{prop:N14}. Upper bounds for $N\ge11$: Theorem~\ref{thm:M}. Row 3 is the largest integer below $\tfrac12\min(M(4,N),M(N-5,N))=\tfrac14N(N-3)$, valid for $N\ge9$. The values for $N\le8$ were also recomputed by the method of Section~\ref{sec:exact} \cite{repo}.}
\label{tab:summary}
\end{table}

\subsection*{How the results were obtained}
Searches, proofs and verifications were carried out by the author with the AI assistant Claude (Anthropic).
Every result was re-checked in a separate session of the same AI model, started without access to our code or reasoning, which wrote its own programs from the statements; a few side remarks were not reviewed and are marked. The reports, the code of both sides and all certificates are public \cite{repo}.
The computer-assisted statements are identified as such, together with what was certified and how (Appendix~\ref{app:data}).

\section{Setting}\label{sec:setting}

\subsection{Bihan's reduction}
Write $\widehat A$ for the $(n+1)\times N$ matrix with columns $(1,a_j)$.
Condition $(U_A)$ (resp.\ $(U_C)$) means that all maximal minors of $\widehat A$ (resp.\ $C$) are nonzero.
Under $(U_A)$ no $n+1$ points of $\A$ lie on a hyperplane, so $P=\conv\A$ is a simplicial polytope, every point of $\A$ on $\partial P$ is a vertex, and the boundary complex of $P$ is a simplicial $(n-1)$-sphere $K$ with $V\le N$ vertices.
Bihan's Theorem~1.3 in \cite{B} (Theorem~A in \cite{D}) says that $\deg F$ equals, up to a global sign fixed by the orientation conventions, the degree of the \emph{vertex map} $(K,C)$ defined next.
Points of $\A$ in the interior of $P$ do not enter. Since the sign of $\deg F$ depends on orientation conventions, we report $|\deg F|$ throughout.
All statements of this paper about polynomial systems depend on this theorem. For several explicit systems we also count the positive zeros of $F$ directly and find the same degree (Sections~\ref{sec:n3}, \ref{sec:exact}, \ref{sec:records}).

\subsection{Vertex maps}
\begin{definition}
Let $K$ be an oriented simplicial $(n-1)$-sphere.
A \emph{vertex map} on $K$ is a family $C=(C_v)_{v\in K}$ of vectors in $\R^n$ such that the $n$ vectors of every facet are linearly independent.
Extending linearly on each facet and projecting radially gives a map $f\colon|K|\to S^{n-1}$ that sends each facet $t$ homeomorphically onto the spherical simplex $S^{n-1}\cap\overline{\cone(C_t)}$, where $\cone(C_t)$ is the open cone spanned by the vectors of $t$.
The \emph{sign} $s_t$ of a facet is its orientation sign in $K$ times $\sign\det(C_t)$ (vertices in the same order).
The \emph{degree} of the vertex map is $\deg f$.
\end{definition}

Counting preimages of a generic point gives
\begin{equation}\label{eq:count}
\deg(K,C)=\sum_{t\,:\,u\in\cone(C_t)}s_t\qquad\text{for every $u$ outside the span of any $n-1$ of the $C_v$.}
\end{equation}
Replacing $C$ by its image under a reflection of $\R^n$ negates the degree, so the set of values of $|\deg|$ is closed under sign change.
Two further facts are used repeatedly.
(i) Every simplicial $2$-sphere is polytopal (Steinitz), so for $n=3$ vertex maps and polynomial systems give the same values (Lemma~\ref{lem:real}). For $n=4$ this fails (Section~\ref{sec:exact}).
(ii) As Bihan proved \cite[Thm.~3.5]{D} (also \cite[Thm.~1.4]{B}), under $(U_C)$ the degree is a function of the signs of the maximal minors of $C$ restricted to the vertices of $P$, that is, of the \emph{chirotope} of the vertex columns. Here is the short reason we use: for every vertex $v$ the point $u=-C_v$ is generic in \eqref{eq:count}, no facet containing $v$ has $-C_v$ in its cone, and ``$-C_v\in\cone(C_t)$'' is a sign condition on $n\times n$ minors by Cramer's rule.

\section{Three variables}\label{sec:n3}

\begin{theorem}\label{thm:n3upper}
Let $n=3$, assume $(U_A)$ and $(U_C)$, and let $V\le N$ be the number of vertices of $P$ (so $V\ge4$).
Let $p$ and $q$ be the numbers of facets of $P$ whose image triangles are positively, respectively negatively, oriented.
Then
\[
4\,|\deg F|\ \le\ \max(p,q)+V-4\ \le\ 3V-8\ \le\ 3N-8 .
\]
\end{theorem}

\begin{proof}
\emph{Reduction.}
The boundary complex $K$ is a simplicial $2$-sphere with $V$ vertices, $3V-6$ edges and $p+q=2V-4$ triangles.
By Bihan's theorem $\deg F$ is the degree of $g\colon\partial P\to S^2$, which maps an outward-ordered facet $t=(i,j,k)$ homeomorphically onto the geodesic triangle $\Delta_t$ spanned by $C_i/|C_i|,C_j/|C_j|,C_k/|C_k|$.
By $(U_C)$ this triangle is non-degenerate, lies in an open hemisphere and has all angles in $(0,\pi)$; its local degree is $\sigma_t=\sign\det(C_i,C_j,C_k)$.
Counting preimages of a generic point gives
\begin{equation}\label{eq:area}
4\pi\deg F=\sum_t\sigma_t\Area(\Delta_t).
\end{equation}

\emph{Gauss--Bonnet.}
Fix a vertex $v$ with link cycle $v_1,\dots,v_m$, traversed in the orientation induced from $\partial P$.
By $(U_C)$, $C_{v_r}\not\parallel C_v$, so the projections $d_r$ of the $C_{v_r}$ to $C_v^\perp$ are nonzero.
Since $\det(C_v,a,b)=\det(C_v,a^\perp,b^\perp)$, the signed angle $\sigma_t\angle_v(\Delta_t)$ of $t=(v,v_r,v_{r+1})$ equals the signed turning angle from $d_r$ to $d_{r+1}$; it is nonzero and lies in $(-\pi,\pi)$.
Summing around the link gives $2\pi w_v$, where $w_v\in\mathbb Z$ is the winding number of the polygon $(d_r)_r$ around $0$.
Since $\Area(\Delta_t)$ is the angle sum minus $\pi$, summing \eqref{eq:area} gives
\begin{equation}\label{eq:gb}
4\deg F=2\sum_v w_v-(p-q).
\end{equation}
(This relation also follows from \cite[equation (3.1) and Corollary~3.2]{HM}; see Remark~\ref{rem:refine}(d).)

\emph{Local inequality.}
Let $\mathrm{pos}_v$ be the number of positive triangles at $v$.
If $\mathrm{pos}_v\ge1$ then $2\pi w_v$ is at most the sum of the positive angles at $v$, which is $<\pi\,\mathrm{pos}_v$; so $2w_v\le\mathrm{pos}_v-1$.
If $\mathrm{pos}_v=0$ then $w_v\le-1$, and again $2w_v\le\mathrm{pos}_v-1$.
Summing, $2\sum_vw_v\le3p-V$.

\emph{Conclusion.}
By \eqref{eq:gb}, $4\deg F\le 3p-V-p+q=p+V-4$.
Applying this to $-C$, which negates the degree and exchanges $p$ and $q$, gives $-4\deg F\le q+V-4$.
Finally $\max(p,q)\le2V-4$ and $V\le N$.
\end{proof}

\smallskip
\noindent\emph{Dates.} Our first note with this bound is dated November 26, 2026 (it is in the history of the repository \cite{repo}). The same upper bound for $n=3$ also appears in a preprint by S.~Levinstein \cite{Lev}, posted later the same day.
\smallskip

For the lower bound we work with vertex maps on oriented simplicial $2$-spheres.

\begin{lemma}[Realization]\label{lem:real}
If $(K,C)$ is a vertex map on a simplicial $2$-sphere with $V\ge5$ vertices and every three of the $C_v$ are linearly independent, then $|\deg(K,C)|\in\D(3,V-4)$, realised by a system with $N=V$ monomials. (For $V=4$, $k=0$, there is nothing to realise.)
\end{lemma}
\begin{proof}
By Steinitz's theorem \cite{Ziegler} $K$ is the boundary complex of a simplicial $3$-polytope; a small perturbation of its vertices gives $(U_A)$.
Take these vertices as exponents and $C$ as coefficient matrix; $(U_C)$ holds.
By Bihan's theorem $\deg F=\pm\deg(K,C)$.
\end{proof}

\begin{lemma}[Gluing]\label{lem:glue}
Let $(K_1,C^1)$ and $(K_2,C^2)$ be vertex maps on $2$-spheres, $t_1=(a,b,c)$ a positive triangle of $K_1$ and $t_2=(x,y,z)$ a negative triangle of $K_2$.
Let $M\in GL_3(\R)$ with $MC^2_x=C^1_a$, $MC^2_y=C^1_c$, $MC^2_z=C^1_b$.
Let $K$ be the connected sum $(K_1\setminus t_1)\cup(K_2\setminus t_2)$ with $x\sim a$, $y\sim c$, $z\sim b$, and put $C=C^1$ on $K_1$ and $C=MC^2$ on the other vertices of $K_2$.
Then $\det M>0$, $K$ is an oriented simplicial $2$-sphere with $V_1+V_2-3$ vertices, and after a small generic perturbation of $C$,
\[
\deg(K,C)=\deg(K_1,C^1)+\deg(K_2,C^2).
\]
\end{lemma}
\begin{proof}
$\det M=\det(C^1_a,C^1_c,C^1_b)/\det(C^2_x,C^2_y,C^2_z)$; the numerator is negative because $t_1$ is positive, the denominator is negative because $t_2$ is negative.
Under the identification $t_2$ becomes $(a,c,b)$, so the two removed triangles induce opposite orientations on the circle $abc$ and the orientations fit together; no edge is doubled.
Since $\det M>0$, $(K_2,MC^2)$ has the same degree and triangle signs as $(K_2,C^2)$.
For generic $u$, count preimages:
\[
\deg(K,C)=\bigl(\deg(K_1,C^1)-\sigma_{t_1}[u\in\cone C^1_{t_1}]\bigr)+\bigl(\deg(K_2,C^2)-\sigma_{t_2}[u\in\cone MC^2_{t_2}]\bigr).
\]
The two cones coincide and $\sigma_{t_2}=-\sigma_{t_1}$, so the corrections cancel.
A small perturbation that makes every triple of columns independent keeps every facet triple independent and does not change the degree.
\end{proof}

\emph{The gadget.} Let $K_G$ be the oriented $7$-vertex sphere with triangles
\[
(0,3,4),(4,3,2),(0,4,5),(3,0,6),(5,4,2),(6,2,3),(1,5,2),(0,5,6),(6,1,2),(6,5,1),
\]
and
\[C^G=\bigl((6,-15,2),(16,-15,-7),(-10,-20,13),(18,11,3),(-1,3,-10),(12,14,12),(-7,1,-2)\bigr).\]
Exact computation shows that every triple of the $C^G_v$ is independent, $\deg(K_G,C^G)=3$, and $(0,3,4)$ is the only negative triangle.

\begin{theorem}\label{thm:n3}
For every $k\ge1$, $\D(3,k)=\{0,1,\dots,\lfloor(3k+4)/4\rfloor\}$, and for every $n\ge1$, $\D(n,3)=\{0,1,\dots,\lfloor(3n+4)/4\rfloor\}$.
\end{theorem}

\begin{proof}
The upper bound is Theorem~\ref{thm:n3upper}; the statement for $\D(n,3)$ follows by \cite[Thm.~3]{B}.

\emph{Base cases.} For $V_0=4,5,6,7$ the following vertex maps have degree $\lfloor(3V_0-8)/4\rfloor=1,1,2,3$ (exact computation; every triple of columns independent):
\begin{itemize}
\item $V_0=4$: triangles $(0,1,2),(0,3,1),(1,3,2),(0,2,3)$;\\ $C=\bigl((1,0,0),(0,1,0),(0,0,1),(-1,-2,-3)\bigr)$.
\item $V_0=5$: triangles $(0,1,3),(1,2,3),(2,0,3),(1,0,4),(2,1,4),(0,2,4)$;\\ $C=\bigl((1,0,1),(1,-2,-2),(0,1,0),(1,-1,0),(-2,0,2)\bigr)$.
\item $V_0=6$: triangles $(0,1,4),(1,2,4),(2,3,4),(3,0,4)$, $(1,0,5),(2,1,5),(3,2,5),(0,3,5)$;\\ $C=\bigl((-1,1,-2),(1,1,1),(1,0,-2),(-2,2,1),(1,-2,2),(-1,-2,0)\bigr)$.
\item $V_0=7$: the gadget.
\end{itemize}

\emph{Induction.} A vertex map of degree $d>0$ has a positive triangle, since otherwise every term of \eqref{eq:count} would be $\le0$.
Gluing the gadget along its negative triangle (Lemma~\ref{lem:glue}) gives degree $d+3$ on $V+4$ vertices. The triangle signs of the glued map are those of the two pieces (because $\det M>0$), so the nine positive triangles of the gadget remain, and the glued map again has positive triangles.
Since $\lfloor(3(V+4)-8)/4\rfloor=\lfloor(3V-8)/4\rfloor+3$, induction from the base cases gives vertex maps attaining the bound for every $V\ge4$.

\emph{Conclusion.} Lemma~\ref{lem:real} gives $\max\D(3,k)=\lfloor(3k+4)/4\rfloor$.
Adding an interior point of $\A$ with a generic column does not change the degree \cite[Thm.~C]{D}, so $\D(3,k-1)\subseteq\D(3,k)$; the maximum increases by at most $1$ with $k$, so induction on $k$ from $\D(3,1)=\{0,1\}$ \cite[Thm.~2$'$]{B} fills in all smaller values.
\end{proof}

\begin{remark}[Explicit systems]
For $N=7$ the system with
\[\A=\{(13,11,18),(25,10,1),(18,18,8),(5,18,1),(0,10,6),(5,0,0),(17,2,6)\}\]
and
\[
C=\begin{pmatrix}
-2&2&-7&9&3&-4&2\\
-6&2&-1&3&9&-3&2\\
7&10&-7&3&-4&-9&-10
\end{pmatrix}
\]
satisfies $(U_A)$, $(U_C)$ and has $|\deg F|=3$ by Bihan's formula at $25$ generic points; independently, five positive zeros with Jacobian signs $+,+,+,-,+$ are certified by an interval Krawczyk test (completeness of this list is not claimed).
For $N=8$ there is a system with $|\deg F|=4$ whose boundary complex is the $8$-vertex sphere with valences $(5,5,5,5,5,5,3,3)$, all twelve triangles of the same sign; it is the equality case of Theorem~\ref{thm:n3upper}.
Following the proof of Theorem~\ref{thm:n3}, systems for $N=5,\dots,16$ were built and verified exactly; they give $|\deg F|=1,2,3,4,4,5,6,7,7,8,9,10$ \cite{repo}.
\end{remark}

\begin{remark}[Related work]
For simplicial maps $S^2\to\partial\Delta^3$, Madahar and Sarkaria \cite{MS} showed that degree $d\ge3$ needs $2d+2$ vertices; see also \cite{Rya} and, for maps of spheres onto the boundary of a simplex in higher dimension, \cite{BGT,AM}.
That problem is more rigid (each triangle maps onto a face of the tetrahedron), and its bound $d\le(V-2)/2$ is weaker than $\lfloor(3V-8)/4\rfloor$ for $V>4$.
\end{remark}

\section{An identity in every dimension and the upper bound for \texorpdfstring{$n=4$}{n=4}}\label{sec:upper}

Let $K$ be a simplicial $3$-sphere with $f_0=V$ vertices, $f_1=E$ edges and $f_3$ facets; then $f_3=E-V$ (Euler's formula and the Dehn--Sommerville relations).
Let $(K,C)$ be a vertex map in $\R^4$, and let $p$ and $q$ be the numbers of facets with $s_t=+1$ and $s_t=-1$.

\emph{Links.} For a vertex $v$, orient $\lk(v)$ by putting $v$ first and orient $C_v^\perp$ so that $(C_v,\text{basis})$ is positive.
Projecting the vectors of the neighbours of $v$ to $C_v^\perp\cong\R^3$ gives a vertex map on the $2$-sphere $\lk(v)$ in which the triangle $t\setminus v$ has sign $s_t$; its degree is the \emph{link degree} $w_v$.
For an edge $e$ define the integer $w_e$ by $2\pi w_e=\sum_{t\supset e}s_t\theta_t(e)$, where $\theta_t(e)\in(0,\pi)$ is the dihedral angle of the spherical simplex of $t$ at $e$.
Let $p_e$ be the number of positive facets containing $e$.
Let $\mu$ be the rotation invariant probability measure on $S^3$, applied to cones.

\begin{theorem}\label{thm:M}
For every vertex map on a simplicial $3$-sphere, and either orientation,
\[
4\deg<2f_3-\tfrac12E-\tfrac12q .
\]
Consequently $|\deg|<(3E-4V)/8\le(3V^2-11V)/16$.
\end{theorem}

\begin{proof}
\emph{Step 1.} Let $t$ be a facet and $u=\sum_{k\in t}c_kC_k$ with all $c_k\ne0$. For $v\in t$ let $L_{t,v}=\{u:c_j>0\text{ for all }j\in t\setminus v\}$. Then
\[
\#\{v\in t:u\in L_{t,v}\}=4\cdot[\text{all }c_k>0]+[\text{exactly one }c_k<0].
\]

\emph{Step 2.} Multiply by $s_t$, sum over $t$ and integrate against $\mu$.
By \eqref{eq:count}, $\sum_ts_t\mu(\cone(C_t))=\deg$.
$L_{t,v}=\R C_v+\cone(C_j:j\in t\setminus v)$, so $\mu(L_{t,v})$ is the normalised solid angle in $C_v^\perp$ of the cone spanned by the projections of the other three vectors, and by \eqref{eq:count} one dimension lower $\sum_{t\ni v}s_t\mu(L_{t,v})=w_v$. Hence
\begin{equation}\label{eq:identity}
4\deg=\sum_vw_v-X+Y,\qquad X=\sum_{s_t=+1}D_t,\quad Y=\sum_{s_t=-1}D_t,
\end{equation}
where $D_t$ is the $\mu$-measure of the points with exactly one negative coordinate in the basis $C_t$.

\emph{Step 3.} The map $u\mapsto-u$ exchanges the orthants with exactly one and exactly three negative coordinates, so both families have measure $D_t$; the positive orthant has positive measure. So $0<D_t<\tfrac12$.

\emph{Step 4.} Applying \eqref{eq:gb} to each link gives $4w_v=2\sum_{e\ni v}w_e-(p_v-q_v)$, where $p_v,q_v$ count the facets at $v$ by sign; summing over $v$, $\sum_vw_v=\sum_ew_e-(p-q)$.

\emph{Step 5.} All dihedral angles lie in $(0,\pi)$, so $2\pi w_e<\pi p_e$ and $w_e\le(p_e-1)/2$ (if $p_e=0$ then $w_e\le-1$). As $\sum_ep_e=6p$, $\sum_ew_e\le3p-E/2$.

\emph{Step 6.} Combining, $4\deg\le2p+q-E/2-X+Y<2f_3-E/2-q/2$; the inequality is strict because $X>0$ if $q=0$ and $Y<q/2$ otherwise.
For the consequence choose the orientation with $\deg\ge0$, drop $q$, and use $f_3=E-V$ and $E\le\binom V2$ (by the upper bound theorem \cite{McM70}, $M(4,N)=N(N-3)/2$).
\end{proof}

\begin{remark}\label{rem:refine}
(a) If all facets have the same sign, Step~5 gives $4\deg<\sum_e\lfloor(m_e-1)/2\rfloor-f_3$, where $m_e$ is the number of facets containing $e$.
(b) Steps 1--3 hold verbatim for vertex maps on simplicial $(n-1)$-spheres for every $n\ge3$: $n\deg=\sum_vw_v-X+Y$ with $0<D_t<\tfrac12$. For $n=3$, $D_t=(3\pi-\text{angle sum})/4\pi$ and the identity is \eqref{eq:gb}.
(c) The proof does not use that $K$ is a sphere or polytopal; it holds on every closed oriented combinatorial $3$-manifold.
(d) Steps 1--3 are a signed, summed form of the classical angle-sum relations for spherical simplices (Gram, Sommerville; see McMullen \cite{McM75}). Identity \eqref{eq:identity} is not new. A vertex map is a complete simplicial multi-fan in the sense of Hattori and Masuda \cite{HM}. For generic $u$ let $A_k$ be the sum of $s_t$ over the facets $t$ in which $u$ has exactly $k$ negative coordinates. By \cite[equation (3.1) and Corollary~3.2]{HM}, $A_k$ does not depend on $u$, $A_k=A_{n-k}$, and $\sum_vw_v=n\deg+A_1$. So $X-Y=A_1$ is an integer, and the integration in Step~2 is not needed. The relation of Step~4 and \eqref{eq:gb} follow from the same two statements. Version~1 of this paper said that we had not found \eqref{eq:identity} in the literature; our search had missed \cite{HM}. The inequalities of Steps~3, 5 and 6 are not in \cite{HM}.
\end{remark}

\begin{corollary}\label{cor:upper}
$\max\D(4,N-5)<(3N^2-11N)/16$, and by duality the same holds for $\D(N-5,4)$. (The bound of Theorem~\ref{thm:M} increases with $V$, and $V\le N$.)
\end{corollary}

\section{The lower bound for \texorpdfstring{$n=4$}{n=4}: cyclic polytopes}\label{sec:lower}

Let $V=2m+1\ge5$ and let $K$ be the boundary complex of the cyclic polytope $C(V,4)$: vertices $0,\dots,V-1$ and, by Gale's evenness condition \cite{Gale}, facets $\{i,i+1,j,j+1\}$ (indices mod $V$) with four distinct elements; $f_3=V(V-3)/2$.
Let
\[
\gamma(t)=(\cos t,\sin t,\cos3t,\sin3t),\qquad x_i=\pi i/V,\qquad C_i=(-1)^i\gamma(x_i).
\]
The curve $\gamma$ is the symmetric moment curve of Barvinok and Novik \cite{BN}. Since $\gamma(t+\pi)=-\gamma(t)$, the $C_i$ are the $V$ equally spaced points $\gamma(2\pi(m+1)i/V)$ taken in star order. The construction is the four-dimensional analogue of Bihan's sharp examples for $n=2$ \cite{B}, with the circle replaced by the symmetric moment curve; the curve also appears in Smilansky's bicyclic polytopes \cite{Smi}.

\begin{lemma}\label{lem:det}
$\det(\gamma(y_1),\gamma(y_2),\gamma(y_3),\gamma(y_4))=c\prod_{a<b}\sin(y_b-y_a)$ for a nonzero constant $c$.
\end{lemma}
\begin{proof}
$\gamma(t)$ is an invertible linear image of $e^{-3it}(1,z,z^2,z^3)$ with $z=e^{2it}$. In the Vandermonde determinant write $z_b-z_a=2ie^{i(y_a+y_b)}\sin(y_b-y_a)$; each $y_a$ occurs in three pairs, and the exponential factors cancel against $\prod_ae^{-3iy_a}$.
\end{proof}

\begin{theorem}\label{thm:C}
This is a vertex map, all facets have the same sign, and $|\deg|=m(m-1)/2=(V-1)(V-3)/8$.
\end{theorem}

\begin{proof}
For $a<b$, $0<x_b-x_a<\pi$, so by Lemma~\ref{lem:det} every $4\times4$ minor of $C$ is nonzero.

\emph{Signs.} A facet is \emph{non-wrap} if it is $\{i,i+1,j,j+1\}$ with $0\le i$, $i+2\le j$, $j+1\le V-1$, and \emph{wrap} if it is $\{0,j,j+1,V-1\}$.
For a sorted facet $f_1<\dots<f_4$, $\sign\det(C_f)=\sign(c)(-1)^{f_1+f_2+f_3+f_4}$, which is $\sign(c)$ for non-wrap and $-\sign(c)$ for wrap facets ($V$ odd).
Realising $K$ on the moment curve, the coherent orientation is $+$ on non-wrap and $-$ on wrap facets. So $s_f=\sign(c)$ for every facet.

\emph{Degree.} Since all signs agree, $|\deg|$ is the number of facets $f$ with $u\in\cone(C_f)$. Take $u=\gamma(\tau)$ with $0<\tau<x_1$.
Writing $u=\sum_{k\in f}c_kC_k$, Cramer's rule and Lemma~\ref{lem:det} give
\[
(-1)^kc_k=\prod_{j\in f,\,j<k}\frac{\sin(\tau-x_j)}{\sin(x_k-x_j)}\cdot\prod_{j\in f,\,j>k}\frac{\sin(x_j-\tau)}{\sin(x_j-x_k)} .
\]
All denominators are positive, $\sin(\tau-x_j)<0$ iff $j\ge1$, and $\sin(x_j-\tau)<0$ iff $j=0$.
A non-wrap facet with $i\ge1$ has coefficient signs $(-1)^i,(-1)^i,(-1)^j,(-1)^j$ and is counted iff $i,j$ are even: $\binom{m-1}2$ facets.
Non-wrap facets with $i=0$ have $c_1<0$.
A wrap facet has signs $+,(-1)^j,(-1)^j,+$ and is counted iff $j$ is even: $m-1$ facets.
The total is $\binom{m-1}2+(m-1)=\binom m2$.
\end{proof}

\begin{corollary}\label{cor:lower}
$\max\D(4,N-5)\ge(N-1)(N-3)/8$ for odd $N$ and $\ge(N-2)(N-4)/8$ for even $N$; by duality the same holds for $\D(N-5,4)$. Hence
\[
\tfrac18\le\liminf_N\frac{\max\D(4,N-5)}{N^2}\le\limsup_N\frac{\max\D(4,N-5)}{N^2}\le\tfrac3{16}.
\]
\end{corollary}
\begin{proof}
Odd $N$: exponents $a_i=(i,i^2,i^3,i^4)$ realise $C(N,4)$ with $(U_A)$, and the coefficients of Theorem~\ref{thm:C} satisfy $(U_C)$. Even $N$: add a monomial in the interior of the Newton polytope of the system for $N-1$ \cite[Thm.~C]{D}.
\end{proof}

\begin{remark}
On $\partial C(V,4)$ the edges $\{i,i+1\}$ lie in $V-2$ facets, the edges $\{i,i+2\}$ in $3$ and all others in $4$. Remark~\ref{rem:refine}(a) gives $|\deg|<V(V-3)/8$ for same-sign maps on this complex, so Theorem~\ref{thm:C} is within $(V-3)/8$ of the best same-sign value there, and optimal for odd $V\le11$.
Explicit integer systems for $N=5,\dots,14$, verified exactly with Bihan's formula, give $|\deg F|=1,1,3,3,6,6,10,10,15,15$ \cite{repo}.
\end{remark}

\section{Cyclic polytopes and linking numbers}\label{sec:linking}

Let $V\ge5$ and let $K=\partial C(V,4)$ with vertices $0,\dots,V-1$ in cyclic order.
Its facets are $F_{ij}=\{i,i+1,j,j+1\}$, one for each unordered pair of disjoint edges $e_i=\{i,i+1\}$, $e_j=\{j,j+1\}$ of the $V$-cycle.
Given a vertex map $C$ on $K$, let $x_i=C_i/|C_i|\in S^3$, let $a_i$ be the short great-circle arc from $x_i$ to $x_{i+1}$, and let $\Gamma=a_0+\dots+a_{V-1}$, a closed oriented polygon on $S^3$; $-\Gamma$ is its image under $x\mapsto-x$.
Orient $S^3$ so that $(t_1,t_2,t_3)$ is a positive tangent basis at $z$ iff $\det(z,t_1,t_2,t_3)>0$, and normalise the orientation of $K$ by $+1$ on the facet $\{0,1,2,3\}$.

\begin{theorem}\label{thm:L}
$\Gamma$ and $-\Gamma$ are disjoint, and $\deg(K,C)=\tfrac12\lk(\Gamma,-\Gamma)$.
\end{theorem}

\begin{proof}
\emph{Disjointness.} A common point of $a_i$ and $-a_j$ gives $\alpha C_i+\beta C_{i+1}+\gamma C_j+\delta C_{j+1}=0$ with nonnegative coefficients, not all zero; the vectors that occur (two, three or four of them, after merging coinciding indices) belong to a common facet and are independent, so all coefficients vanish.

\emph{Orientation.} Put $D_{ij}=\det(C_i,C_{i+1},C_j,C_{j+1})$. Declaring the tuple $(i,i+1,j,j+1)$ positive for $F_{ij}$ is a coherent orientation of $K$: two facets are adjacent across a triangle either as $F_{ij},F_{i,j+1}$, sharing $\{i,i+1,j+1\}$, or as two windows of four consecutive vertices; in both cases replacing the vertex not shared by the new one in the same slot gives the new facet's positive tuple composed with an odd permutation. By the normalisation this is the orientation of $K$, so $s_{F_{ij}}=\sign D_{ij}$.

\emph{Intersection signs.} For an oriented spherical triangle $\Delta(w_0,w_1,w_2)$ and an arc $b=[y_0,y_1]$ meeting it transversally at an interior point, the intersection sign is $\sign\det(w_0,w_1,w_2,y_1)$ (the point is a positive combination $z$ of the $w$'s, the frame $(z,w_1-w_0,w_2-w_0)$ is the frame $(w_0,w_1,w_2)$ times a matrix of positive determinant, and $\det(w,y_1-y_0)$ has the sign of $\det(w,y_1)$ because $y_0$ and $y_1$ lie on opposite sides of the span of the $w$'s).

\emph{Count.} Choose $u$ generic and let $\Sigma=\sum_i\Delta(-u,C_i,C_{i+1})$, the cone from $-u$ over $\Gamma$; $\partial\Sigma=\Gamma$.
A point of $\Delta(-u,C_i,C_{i+1})\cap[-C_j,-C_{j+1}]$ gives $\alpha_0u=\alpha_1C_i+\alpha_2C_{i+1}+\beta_0C_j+\beta_1C_{j+1}$ with $\alpha_0>0$ (by disjointness) and, by genericity of $u$, all coefficients positive and the four indices distinct. So intersection points correspond to facets $F_{ij}$ whose open cone contains $u$, each giving one point for the ordered pair $(i,j)$ and one for $(j,i)$.
The sign of the point is $\sign\det(-u,C_i,C_{i+1},-C_{j+1})=\sign\det(C_j,C_i,C_{i+1},C_{j+1})=\sign D_{ij}$.
Hence $\lk(\Gamma,-\Gamma)=\Sigma\cdot(-\Gamma)=2\sum_{F\,:\,u\in\cone(C_F)}s_F=2\deg$ by \eqref{eq:count}.
\end{proof}

\begin{remark}
(a) The cone argument is that of J.~Viro, who showed \cite[\S6, Thm.~2]{Viro} that for a zero-homologous knot $k$ in $\R P^3$ the degree of a natural map built from the lines through pairs of points of $k$ is twice the self-linking coefficient, the linking number of the two lifts of $k$ to $S^3$. The description of $\partial C(V,4)$ by pairs of disjoint edges of the $V$-cycle is Gale's evenness condition; what is new here is reading it as the secant complex of the polygon, and hence the identification of Bihan's degree with $\tfrac12\lk(\Gamma,-\Gamma)$.
(b) The vertices of the family of Theorem~\ref{thm:C} lie on a torus curve of type $(p,q)=((V-1)/2,(V-3)/2)$, and $\lk(\Gamma,-\Gamma)=pq$, in agreement with Theorem~\ref{thm:C}. (That the polygon is isotopic to this curve in the complement of its antipode was not part of the independent review.)
(c) Theorem~\ref{thm:L} turns the question of the maximal degree on $C(V,4)$ into one of polygonal knot theory: how large can the linking number of a geodesic $V$-gon on $S^3$ with its antipodal image be? A bound $V^2/4+O(V)$ would give the constant $1/8$ on cyclic polytopes.
\end{remark}

\section{Exact values for \texorpdfstring{$N=9$ and $N=10$}{N=9 and N=10}}\label{sec:exact}

\begin{theorem}[computer-assisted]\label{thm:exact}
$\D(4,4)=\{0,1,\dots,6\}$ and $\D(4,5)=\D(5,4)=\{0,1,\dots,8\}$.
Moreover, among all vertex maps on simplicial $3$-spheres with $10$ vertices the largest $|\deg|$ is $9$, attained on exactly one sphere, which is not polytopal.
\end{theorem}

\emph{Lower bounds.} For $N=9$ the system with
\[
\begin{aligned}\A=\{&(3,2,6,6),(4,5,4,2),(6,4,4,1),(3,0,3,3),(2,0,5,5),\\&(6,6,2,6),(0,3,1,4),(3,1,5,2),(2,1,1,0)\},\end{aligned}
\]
\[
C=\begin{pmatrix}
-2&-2&3&-2&-1&-1&3&-3&1\\
5&-7&1&-6&-1&0&-2&3&2\\
8&-5&0&2&-3&-4&1&-1&2\\
0&3&0&2&7&-2&-3&-8&1
\end{pmatrix}
\]
satisfies $(U_A)$, $(U_C)$, has a simplicial Newton polytope with $9$ vertices and $22$ facets, and $|\deg F|=6$ by Bihan's formula in exact arithmetic. For $N=10$ an explicit system of degree $8$ is given in \cite{repo} (folder \texttt{n4k5}); a branch-and-bound search in logarithmic coordinates with a Krawczyk test (double precision; numerical evidence of completeness, not a proof) finds $10$ positive zeros, nine with Jacobian sign $+$ and one with $-$, sum $8$.
On the same exponents there are coefficient matrices of every smaller degree.

\emph{Upper bounds: method.} By Section~\ref{sec:setting}(ii), for every vertex $v$,
\[
\deg(K,C)=\sum_{t\not\ni v,\ -C_v\in\cone(C_t)}s_t,
\]
and the condition $-C_v\in\cone(C_t)$ is a sign condition on $4\times4$ minors.
The chirotope $\chi$ of $C$ satisfies the three-term Grassmann--Pl\"ucker relations \cite{OM}: for every pair $\sigma$ and $a<b<c<d$ the three products $\chi(\sigma ab)\chi(\sigma cd)$, $-\chi(\sigma ac)\chi(\sigma bd)$, $\chi(\sigma ad)\chi(\sigma bc)$ are not all of the same sign.
For a fixed oriented sphere $K$ and bound $d$, we encode in propositional logic a sign assignment on all $4$-subsets satisfying these relations, together with ``the sum above is $\ge d$'' for \emph{every} vertex $v$.
After a small perturbation, which does not change the degree, all $4\times4$ minors of a real vertex map are nonzero; so every real vertex map gives a satisfying assignment, so UNSAT proves that no vertex map on $K$ has $\deg\ge d$; a reflection handles $\deg\le-d$.

\emph{Upper bounds: results.}
There are $1{,}296$ simplicial $3$-spheres with $9$ vertices and $247{,}882$ with $10$ (we enumerated them by bistellar flips \cite{Pachner} and the reviewer compared them with Lutz's lists \cite{Lutz,Lutz10}; the count $1{,}296$ is due to Altshuler and Steinberg \cite{AS}).
For $V=9$, ``$|\deg|\ge7$'' is UNSAT on all $1{,}296$ spheres.
For $V=10$, ``$|\deg|\ge8$'' is UNSAT on all but $39$ spheres, ``$\ge9$'' is UNSAT on $38$ of those, and ``$\ge10$'' is UNSAT on the last one, sphere $\mathcal S$ (Lutz's \texttt{manifold\_3\_10\_249002}; the index refers to his list of all $249{,}015$ triangulated $3$-manifolds with $10$ vertices).
On $\mathcal S$ an explicit integer vertex map of degree $9$ exists, with all $30$ facets of one sign.
$\mathcal S$ is not polytopal: it is absent from Firsching's list of polytopal $10$-vertex spheres \cite{Firsching}, and independently each of the four uniform chirotopes compatible with it has a biquadratic final polynomial \cite{BR}, verified in exact integer arithmetic.
Of the other $38$ spheres where ``$\ge8$'' is satisfiable, $16$ are not polytopal and $22$ are; degree $8$ is attained on each of the $22$.
Since the degree for $V<10$ is at most $6$, $\max\D(4,5)=8$.
That every value below the maximum occurs follows from the explicit families.

\emph{Reliability.}
The UNSAT answers were obtained with two independent encodings (ours and the reviewer's). For $V\le9$ all instances were solved with CaDiCaL, Glucose and MiniSat (the reviewer's also with Lingeling). For $V=10$ both encodings were run on all $247{,}882$ spheres with Glucose~4; CaDiCaL and Lingeling were run on a random sample of $6{,}000$ spheres and on the $39$. For our encoding every UNSAT instance with $V\le10$ either contains the empty clause outright ($52$ and $131$ instances) or has a DRUP proof \cite{DRUP} checked by a small forward RUP checker (Appendix~\ref{app:data}).
Positive controls: fixing $\chi$ to the chirotope of a real configuration gives SAT at its true degree and UNSAT one above, on $450$ random and $16$ exact configurations for $V\le9$ and $598$ for $V=10$.

\begin{remark}
For $N=10$ the answer depends on polytopality and not only on the combinatorics of spheres. We do not know whether the sphere and polytope maxima differ for all large $N$ (Section~\ref{sec:records}).
\end{remark}

\section{Records beyond the cyclic family}\label{sec:records}

\begin{proposition}\label{prop:N12}
There is a system with $n=4$ and $N=12$ monomials, exponents in $[0,95]$ and integer coefficients in $[-14,14]$, satisfying $(U_A)$ and $(U_C)$, with $|\deg F|=11$. Its Newton polytope is simplicial with $f$-vector $(12,60,96,48)$.
\end{proposition}
The degree is computed with Bihan's formula in exact arithmetic. Independently, $13$ positive zeros are certified in exact rational interval arithmetic, $12$ with Jacobian sign $+1$ and one with $-1$; a floating-point branch and bound over the whole orthant finds these $13$ zeros and no others (numerical evidence of completeness, not a proof). The previous lower bound at $N=12$ is $10$ (Corollary~\ref{cor:lower}).

\begin{proposition}\label{prop:N14}
There is a system with $n=4$ and $N=14$ monomials satisfying $(U_A)$ and $(U_C)$, with $|\deg F|=16$. Its Newton polytope is simplicial with $56$ facets, all of the same sign.
\end{proposition}
Before rounding to integers, the exponent vectors are two orbits of $\mathbb Z_7$ acting on $\R^4$ by rotations through $2\pi/7$ and $4\pi/7$ in two orthogonal planes, and the coefficient vectors are two orbits under rotations through $2\pi/7$ and $6\pi/7$. Bihan's formula gives $|\deg F|=16$ in exact arithmetic. Independently, the system has $30$ positive zeros, $7$ with positive and $23$ with negative Jacobian. Existence, local uniqueness and the signs are proved in exact rational interval arithmetic, and so is the absence of zeros outside the cube $|\log x_i|\le8$; that there is no further zero inside the cube rests on a floating-point interval branch and bound with outward rounding. A version with exponents in $[0,51]$ and coefficients in $[-17,16]$ is also given in \cite{repo}. The previous lower bound at $N=14$ is $15$.

\begin{proposition}\label{prop:spheres}
There are vertex maps on simplicial $3$-spheres with $V$ vertices and degree $d$ for
\[
(V,d)=(12,13),\ (13,16),\ (14,17),\ (16,25),\ (18,35),\ (20,41).
\]
None of these six spheres is the boundary of a $4$-polytope.
\end{proposition}
Each sphere is certified by a shelling, each degree in exact integer arithmetic, and each non-polytopality by a short derivation (6 to 60 steps) from the three-term Grassmann--Pl\"ucker relations, checked by a stand-alone program. The best values known on polytopes with the same numbers of vertices are $11,15,16,21,28,36$ (Propositions~\ref{prop:N12}, \ref{prop:N14} for $V=12,14$; Corollary~\ref{cor:lower} otherwise).
These spheres bound the sphere version of the problem; they say nothing about $\D(4,k)$.

\section{Open problems}

\begin{question}
Is $\max\D(4,N-5)=N^2/8+O(N)$? Equivalently, is the constant $1/8$ or larger?
\end{question}

The sphere records of Proposition~\ref{prop:spheres} exceed the polytope values, so a proof of $1/8$ will have to use realisability, not only the combinatorics of $3$-spheres.
On cyclic polytopes, Theorem~\ref{thm:L} reduces the question to bounding $\lk(\Gamma,-\Gamma)$ for geodesic polygons on $S^3$. A companion paper studies the cyclic case in detail.

\begin{question}
Equality in Theorem~\ref{thm:M} up to lower order terms would need a nearly neighbourly sphere in which almost all edges lie in an odd number of facets and wind maximally, with total defect $X=o(N^2)$. Is the constant $3/16$ attained in any sense, for spheres or for polytopes?
\end{question}

\begin{question}
What is $\D(5,5)$? The method of Section~\ref{sec:exact} would need all simplicial $4$-spheres with $11$ vertices.
\end{question}

\subsection*{Note added in version 2}
Two later results bear on these questions. Nothing else in this paper uses them.
On cyclic polytopes, $|\lk(\Gamma,-\Gamma)|\le V^2/4$, so $|\deg|\le V^2/8$ for every vertex map on $\partial C(V,4)$, and the constant on this family is exactly $1/8$ \cite{P2}. This is the companion paper mentioned above.
For every simplicial $4$-polytope with $V$ vertices and every vertex map on its boundary, $12\,|\deg|\le2V^2-7V$ \cite{Psixth}. For $V\ge6$ this improves the bound $(3V^2-11V)/16$ of Theorem~\ref{thm:M} (for polytopes with few edges $(3E-4V)/8$ can be smaller). It gives $12\max\D(4,N-5)\le2N^2-7N$, so over all Newton polytopes the leading constant lies between $1/8$ and $1/6$, and $3/16$ is not attained. In Table~\ref{tab:summary} the upper bounds for $N=11,12,13,14$ become $13,17,20,24$. Whether the constant is $1/8$ remains open. The proof of that bound uses convexity, so it says nothing about simplicial $3$-spheres that are not polytopal; Theorem~\ref{thm:M} covers them.
Both results were found and checked by AI systems, and no human has checked their proofs.

\appendix
\sloppy
\section{Data, certificates and independent checks}\label{app:data}

All programs, data, certificates and review reports are in the repository \cite{repo}, one folder per result:
\begin{itemize}
\item root folder: Theorem~\ref{thm:n3} (systems for $N=5,\dots,16$, gadget, base cases, exact verifier);
\item \texttt{n4-bounds/}: Theorems~\ref{thm:M} and \ref{thm:C}, systems for $N=5,\dots,14$;
\item \texttt{n4k4/}, \texttt{n4k5/}: Theorem~\ref{thm:exact} (sphere lists, encoders, DRUP proofs and checker, positive controls, the non-polytopality certificates for $\mathcal S$);
\item \texttt{n4-records/}, \texttt{n4-records/n14/}: Propositions~\ref{prop:N12}--\ref{prop:spheres};
\item \texttt{n4-linking/}: Theorem~\ref{thm:L} and its numerical checks.
\end{itemize}
The folders \texttt{n4-bounds/}, \texttt{n4k4/} and \texttt{n4k5/} contain a \texttt{review/} subfolder, and the folders \texttt{n4-records/}, \texttt{n4-records/n14/} and \texttt{n4-linking/} a \texttt{referee/} subfolder with the claims submitted, the reviewer's report and the reviewer's code; for the root folder the reviewer's programs are in \texttt{verify/}.
The DRUP proofs were checked with our own forward RUP checker, not with drat-trim or a formally verified checker. Root counts used for corroboration are certified as stated in each section (Krawczyk test \cite{Kraw}); where completeness is only numerical this is said.

\subsection*{Acknowledgement}
The search, the proofs and the verifications were carried out with the AI assistant Claude (Anthropic). Each result was reviewed in a separate AI session with no access to our code.

\end{document}